\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=23mm,bottom=23mm,headheight=15pt]{geometry}
\usepackage{iftex}
\ifPDFTeX
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\else
\usepackage{fontspec}
\fi
\usepackage[english]{babel}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\usepackage{tikz}
\usepackage[expansion=false]{microtype}
\usepackage{hyperref}
\definecolor{navy}{HTML}{15334B}
\definecolor{teal}{HTML}{006C70}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,filecolor=teal,
 pdfauthor={Przemysław Lepiarz},
 pdftitle={Sharp Ptolemaic bounds for fractional packings of incompatible cycles}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\kP}{\kappa_{\rm P}}
\newcommand{\mc}{\operatorname{MaxCut}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{navy}Sharp Ptolemaic bounds for fractional\\[4pt]
packings of incompatible cycles\par}
\vspace{7pt}
{\large Przemysław Lepiarz\par}
\vspace{4pt}
{\small\color{teal}Preprint v1 \enspace$\cdot$\enspace Repository release v4.0 \enspace$\cdot$\enspace December 2026\par}
\vspace{3pt}
{\small \href{https://doi.org/10.5281/zenodo.25710913}{DOI 10.5281/zenodo.25710913}
\enspace$\cdot$\enspace
\href{https://github.com/przemeqq/quantum-network/tree/v4.0/paper/v4.0}{Supplements and certificates}\par}
\end{center}
\begin{abstract}
A single cycle has a known maximum perimeter in an admissible
Ptolemaic pseudometric. Shared vertices can prevent several cycles
from attaining their maxima simultaneously. We determine the largest
total perimeter for cycles of a common length $n\ge4$ with total
weight $T$ and a fractional packing of incompatible subfamilies
of weight at least $\nu$. For even $n$ it is
$nT-2\nu+\nu^2/(nT-4\nu)$. For odd $n$ the correction above
$(n-1)T$ is $(T-\nu)^2/[4((n-2)T+\nu)]$, except for pentagons
when $2\nu\le T<3\nu$. There the correction is
$(T-2\nu)^2/(2T+4\nu)$. Connected examples attain all the bounds.
The proof combines common-diameter mass tests with exact rational
certificates. Both parity cases depend on these computations,
including the bound for squares.
\end{abstract}

\section{From one cycle to a network}
A square can attain perimeter four. Two edge-disjoint squares can
share exactly two vertices that are adjacent in one square and opposite in
the other (Figure~\ref{two-squares}). Their union then contains a triangle. Its largest total
perimeter is $25/4$, a loss of $7/4$ from the sum of the two separate
optima. We ask how the loss depends on the number, length and
weights of the cycles and on the way their constraints overlap.

This question extends the study of the Ptolemaic gap for triangle
decompositions. In that setting, failure of three-colourability
forces a sharp loss of at least $11/20$~\cite{uniform}. A fractional
packing of obstructions gives a lower bound of $11\nu/20$ on the
loss~\cite{triangles}. Tomar discusses these results
in~\cite[§8.6, pp.~51--52, refs.~62 and 64]{tomar}. We keep the packing principle. The local
condition now depends on parity, and the sharp bound depends
nonlinearly on both $T$ and $\nu$.
\subsection{The geometric optimisation problem}
Let $G=(V,E)$ be a finite simple graph with non-negative edge
weights $w_e$. A pseudometric $d$ on $V$ is \emph{admissible}
if it satisfies Ptolemy's inequality for all ordered quadruples
and the mass test for every non-negative vector $u$,
\begin{equation}\label{admissible}
 d_{ij}d_{k\ell}\le d_{ik}d_{j\ell}+d_{i\ell}d_{jk},\qquad
 4\sum_{i<j}u_i u_j d_{ij}\le\left(\sum_i u_i\right)^2 .
\end{equation}
Write $\kP(G,w)=\max_d\sum_e w_e d_e$ over admissible $d$.
Two unit masses give $d_{ij}\le1$, so compactness gives a maximum.
We call the classes at distance zero \emph{sites}. We work only
with vertices incident with positive weight when counting sites.

For a cycle $C$ put $Y_C=\sum_{e\in C}d_e$. For unit weights
the one-cycle maximum is known~\cite[Cor.~17]{wang},
see also~\cite[Cor.~8.32]{tomar}. It is
\begin{equation}\label{single}
 U_n=\begin{cases}
 n,& n\text{ even},\\
 n-1+1/[4(n-2)],& n\text{ odd}.
 \end{cases}
\end{equation}
Thus $U_n-\mc(C_n)$ is zero for even $n$ and $1/[4(n-2)]$
for odd $n$. Our loss measures the effect of using the \emph{same}
pseudometric on several cycles.

\subsection{Which cycles compete?}
Fix $n\ge4$. Let $\mathcal C$ be a finite list of simple $n$-cycles
with capacities $c_C\ge0$. Each occurrence has its own capacity. Put
\begin{equation}\label{weights}
 T=\sum_C c_C>0,\quad w_e=\sum_{C\ni e}c_C,\quad
 W=\sum_e w_e=nT,\quad
 \Delta_n=TU_n-\kP(G,w).
\end{equation}
In particular $\sum_e w_ed_e=\sum_C c_C Y_C$ even when edges recur.
A subfamily is \emph{compatible} if the following condition holds on
its union.
\begin{itemize}
\item For even $n$ the union is bipartite.
\item For odd $n$ a single labelling by $A,B,S$ places one $S$ on
each cycle. On the path that remains after deleting that vertex
the labels alternate between $A$ and $B$.
\end{itemize}
The two-site cut metric or the three-site construction in
Section~\ref{sharp} then attains every $U_n$ simultaneously.
A \emph{packing} assigns non-negative weights $\alpha_I$ to
incompatible subfamilies $I$ in which the cycles are pairwise
edge-disjoint. Its weight is $\nu$ if
\begin{equation}\label{capacity}
 \sum_{I\ni C}\alpha_I\le c_C\quad(C\in\mathcal C),
 \qquad \sum_I\alpha_I=\nu.
\end{equation}
Subfamilies may overlap. Only the cycles within each particular
$I$ must have disjoint edges. Each $I$ has size at least two,
so $2\nu\le T$. Scaling down attains any smaller packing weight.

\section{The exact bound}
Let $P_n(T,\nu)$ be the supremum of $\kP(G,w)$ over the lists in
\eqref{weights} admitting a packing of weight at least $\nu$.
The graph and the list both vary. A particular graph may have
a strictly smaller value.

\begin{thm}\label{main}
Fix $n\ge4$, $T>0$ and $0\le 2\nu\le T$. For every admissible
graph and list, $\kP(G,w)\le P_n(T,\nu)$, or equivalently
$\Delta_n\ge TU_n-P_n(T,\nu)$. The maximum over all such graphs and
lists is
\begin{equation}\label{formula}
\boxed{\displaystyle
 P_n(T,\nu)=
 \begin{cases}
 nT-2\nu+\dfrac{\nu^2}{nT-4\nu},& n\text{ even},\\[6pt]
 4T+\dfrac{(T-2\nu)^2}{2T+4\nu},& n=5,\quad 2\nu\le T\le3\nu,\\[6pt]
 (n-1)T+\dfrac{(T-\nu)^2}{4((n-2)T+\nu)},&\text{remaining odd cases}.
 \end{cases}}
\end{equation}
A connected graph with pairwise edge-disjoint cycles attains each
value and has maximum packing weight exactly $\nu$ for the given list.
For integral $T,\nu$ the cycles can have unit capacity.
\end{thm}

For a unit-capacity list and a non-integral packing weight the
formula remains an upper bound. The assertion of sharpness for
real parameters allows real capacities.
\begin{cor}\label{gap}
For an incompatible decomposition into $t\ge2$ edge-disjoint
$n$-cycles of unit weight, the least possible loss is
\[
 tU_n-P_n(t,1)=
 \begin{cases}
 2-1/(nt-4),& n\text{ even},\\[3pt]
 1/6,&(n,t)=(5,2),\\[3pt]
 \dfrac{t}{4x}-\dfrac{(t-1)^2}{4(tx+1)},&\text{otherwise},\quad x=n-2.
 \end{cases}
\]
\end{cor}
\begin{proof}
The full family is itself an obstruction of weight one. Conversely,
a list admitting a positive packing cannot be compatible.
Apply Theorem~\ref{main} with $\nu=1$. At $n=5,t=3$ the odd
expressions agree.
\end{proof}
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n$ & $T$ & $\nu$ & $P_n(T,\nu)$ & $TU_n-P_n(T,\nu)$\\
\midrule
4 & 2 & 1 & $25/4$ & $7/4$\\
4 & 5 & 2 & $49/3$ & $11/3$\\
5 & 2 & 1 & $8$ & $1/6$\\
5 & 3 & 1 & $12+1/10$ & $3/20$\\
5 & 5 & 2 & $20+1/18$ & $13/36$\\
7 & 5 & 2 & $30+1/12$ & $1/6$\\
\bottomrule
\end{tabular}
\end{center}
\section{Upper bounds}\label{upper}
We give the reduction in full, stating precisely where the longer
geometric estimates enter. For fixed $d$ take a packing of weight
exactly $\nu$ and put $q_C=c_C-\sum_{I\ni C}\alpha_I$. For any
numbers $f_C$ we have
\begin{equation}\label{split}
 \sum_C c_C f_C=\sum_I\alpha_I\sum_{C\in I}f_C+\sum_C q_C f_C .
\end{equation}
The identity uses occurrences, so it remains valid on shared edges.
The case $\nu=0$ follows from \eqref{single}. We now take $\nu>0$.

\subsection{Even lengths}
The companion theorem~\cite[Thm.~1]{odd} applies to a packing of
odd cycles subject to \emph{edge} capacities $w_e$. For total
packing weight $b>0$ and total edge weight $W$, it gives
\begin{equation}\label{edge}
 \kP(G,w)\le W-b+\frac{b^2}{4(W-2b)} .
\end{equation}
We need only $W/b\ge4$. Appendix F of~\cite{odd} proves this case
using the diameter estimates in its Appendices A--D. These require
the rational certificates 051, 054, 058, 065 and 066. The same proof
appears in~\cite[§§2--7]{even}.
Grenfell~\cite[Theorem~A.1]{grenfell} proves the same expression with
$b=W-\operatorname{MaxCut}(G,w)$ for CAT$(0)$ tables with four-label
mass tests and $\operatorname{MaxCut}(G,w)\ge19W/20$. Here $b$ comes
from a packing and may be smaller than the cut deficit.

For each $I$ in the packing, its union has even degrees and an even
number of edges. It contains an odd cycle since it is not bipartite.
Delete the edges of that cycle. All degrees remain even, and an odd
number of edges remains. Decomposing the remainder into cycles
therefore gives a second odd cycle. Give both cycles weight
$\alpha_I$. An edge belongs to at most one of the two, so its load
is at most $\sum_{C\ni e}\sum_{I\ni C}\alpha_I\le w_e$.
We obtain $b=2\nu$, hence $W/b=nT/(2\nu)\ge n\ge4$.
Substitution in~\eqref{edge} proves the even case.

\subsection{The common-diameter estimate for odd lengths}
The following input concerns unit capacities on an edge-disjoint
list. It includes a regime where the estimate need not be sharp.
\begin{lem}\label{unit}
Let $t\ge1$ edge-disjoint cycles of a common odd length $n\ge5$
admit a packing of weight $v$ with unit capacities. For every
admissible $d$,
\begin{equation}\label{ordinary}
 \sum_C Y_C\le(n-1)t+\frac{(t-v)^2}{4((n-2)t+v)}.
\end{equation}
\end{lem}

\begin{proof}[Proof from the local estimates in Supplement D]
The cases $v=0$ and $D=\max d_{ij}=0$ follow from~\eqref{single}
and non-negativity, respectively. Otherwise put $x=n-2$, $s=\sqrt{1-D}$ and
\[
 L=\frac{xt+v}{t-v},\quad M=\frac{(L+1)s^2+1/(4L)}D,
 \quad e_C=Y_C/D-(n-1),\quad d_C=M-e_C.
\]
We have $L\ge x\ge(n-1)/2$. Unit masses on the cycle and masses
$L-(n-1)/2$ on the two diameter endpoints give $d_C\ge0$ by
\cite[§1]{decomp} and \cite[Lemma~10 and Theorem~11]{wang}.
Since $(t-v)(L+1)=(n-1)t$, the right-hand side of~\eqref{ordinary}
is $t(n-1)D+(t-v)DM$. We therefore need $\sum_C d_C\ge vM$.
Suppose this fails. The following three arguments use the same
capacity sum, with different charges on the cycles.

\emph{Lengths $n\ge9$ (Supplement D, Theorem 3, §4).}
Equation~(9) of~\cite{packing} selects an incompatible $I$ with
$\sum_{C\in I}d_C<M$. Indeed, otherwise summing against $\alpha_I$
and using the capacities gives at least $vM$. In particular every
$e_C$ on this $I$ is positive. Section~4.1 of~\cite{packing}
bounds $s$ from the assumed excess in the mean perimeter.
It shows that each of these cycles has one monochromatic edge and
excludes an odd rim using~\cite[§3]{long}. The remaining obstruction
is an odd path with both ends blocked. The path test and its
long-path estimates in~\cite[§4 and §§5.1--5.2]{long} exclude
lengths at least three. For length one, apply the assignment
and mass transfers in~\cite[§§4.2--4.6]{packing}.

\emph{Length seven (Supplement D, Theorem 4, §5).}
Here the path estimate requires a common shift $\Pi$. With
$\tau=t/v$, formula~(24) of~\cite{packing} gives, under the assumed
violation,
\[
 d_C\ge\Pi,\qquad
 \sum_{C\in I}(d_C-\Pi)\ge M-\tau\Pi .
\]
The single-cycle test and the path and rim bounds are in §§5.2--5.8.
The non-negative shifted charges may be summed against the packing.
Thus $\sum_C d_C\ge t\Pi+v(M-\tau\Pi)=vM$, a contradiction.

\emph{Length five (Supplement D, Theorems 6 and 7, §§6--7).}
Use unscaled perimeters, put $u=\max_C(Y_C-4)$,
$\tau=t/v$ and $F(q)=(q-1)^2/[4(3q+1)]$.
If $u\ge115/1444$, (37) of~\cite{packing} gives
$\sum_{C\in I}(4+u-Y_C)\ge\tau u-F(\tau)$ for each $I$.
The summands are non-negative, so the capacity sum gives
$\sum_C(Y_C-4)\le vF(\tau)$.
Otherwise §7.1 takes $a=\min(1/7,\max(s,1/10))$ and
$V=a-3a^2\ge u$. Sections 7.2--7.6 of~\cite{packing}, together with
the cases settled in §7.1, prove (52) there,
$\sum_{C\in I}(Y_C-4)\le |I|V-a-a^2$.
The proof uses the pair estimate in~\cite[§6]{decomp} and
the configurations in~\cite{pentagons} for the rim and path
exclusions of~\cite[§7]{packing}. Allow $V$ for each unit of
unused capacity in~\eqref{split}. Then
\[
 \sum_C(Y_C-4)\le tV-v(a+a^2)
 =v\bigl((\tau-1)a-(3\tau+1)a^2\bigr)\le vF(\tau)
\]
by completing the square. In both cases this is~\eqref{ordinary}.
The sharper result for dense pentagon packings is separate and
does not enter this lemma.
\end{proof}

\paragraph{From unit to real capacities.}

To pass to \eqref{weights}, first suppose all $\alpha_I,q_C$ in
\eqref{split} are rational with common denominator $N$.
Take $N\alpha_I$ disjoint copies of the union for each $I$ and
$Nq_C$ copies of the single cycle for each $C$. Keep every vertex
identification inside each copy. Pull $d$ back to these vertices.
It is admissible, since one can group all masses with the same
image in~\eqref{admissible}. The resulting $NT$ cycles are
edge-disjoint and have a unit-capacity packing of weight $N\nu$.
Equation~\eqref{split} with $f_C=Y_C$ shows that the total perimeter
has been multiplied by $N$. Apply Lemma~\ref{unit} and divide by $N$.

For real data, approximate the $\alpha_I,q_C$ separately by
non-negative rationals and recover $c_C$ from them. For the fixed
$d$, both sides are continuous. This proves the third line of
\eqref{formula} and a preliminary bound when $n=5$.
\subsection{Pentagons between pairs and triples}
At $n=5$ and $T=3\nu$ the preceding bound is already $4T+\nu/10$.
Suppose now that $n=5$ and $2\nu\le T<3\nu$. Some pair has positive
packing weight, since using only subfamilies of size at least three
would require $T\ge3\nu$. The proof in~\cite{pairs}
uses the best incompatible pair in the packing to select a
parameter for testing every triple. Fix $d$ and let $8b_0$ be
the largest sum of the two perimeters among pairs of positive
packing weight. Each such pair has
sum at most eight~\cite[§6]{decomp}. Set
\[
 a=\min\{1/10,\sqrt{1-D},\sqrt{1-b_0}\},\qquad \lambda=2a-2a^2.
\]
The local estimates proved in~\cite[§§2--4]{pairs} are
\begin{equation}\label{pent}
 Y_C-4\le\lambda,\qquad
 \sum_{C\in I}(Y_C-4)\le(|I|-2)\lambda-8a^2
 \quad(\alpha_I>0).
\end{equation}
For a pair the second inequality follows from $b_0\le 1-a^2$.
For $0<a<1/10$ the mixed mass test of~\cite[§2]{pairs}
gives $Y_C-4\le a-3a^2$. For $m=|I|\ge4$ this suffices, since
\[
 (m-2)\lambda-8a^2-m(a-3a^2)=(m-4)(a+a^2).
\]
For $m=3$ this difference is negative. The proof uses the shared
vertices of the three cycles. It reduces them to twelve configurations,
handles $0<a\le1/14$ by explicit inequalities and verifies the
remaining interval with 25 trees and 257 terminal cases over the
rationals. The endpoints $a=0,1/10$ are handled in~\cite[§2]{pairs}.
Apply \eqref{split} with $f_C=Y_C-4$ and use \eqref{pent}.
Set $r=T-2\nu$ and $H=2T+4\nu$. Then
\begin{align*}
 \sum_C c_C(Y_C-4)
 &\le (T-2\nu)\lambda-8\nu a^2\\
 &=2ra-Ha^2
 =\frac{r^2}{H}-H\left(a-\frac rH\right)^2.
\end{align*}
This proves the second line of \eqref{formula}. The two odd
expressions agree at $T=3\nu$. The restriction to a single parameter
is essential in this proof. Optimising each pair and each triple
separately would allow the larger correction $r/10$ in the interior of the interval.

\section{Attainment}\label{sharp}
We now construct connected examples. For three labels $A,B,S$ let
their \emph{profile} be the total weights of the edges of types
$AB,AS,BS$, in this order. Within-class edges have length zero in
a pseudometric pulled back from the labels. For a profile
$(h,k,k)$ with $h>0$ and $0\le k\le h$, let $u=k/(2h)$ and set
\begin{equation}\label{metric}
 d_{AB}=1-u^2,\qquad d_{AS}=d_{BS}=(1+u)/2 .
\end{equation}
The triangle inequalities hold. Every quadruple repeats a site, so
Ptolemy's inequality follows. For masses $x,y,z$ at $A,B,S$ the
right side of the mass test minus the left side equals
\[
 (z-u(x+y))^2+(1-u^2)(x-y)^2\ge0 .
\]
The value of this construction is
\begin{equation}\label{value}
 h(1-u^2)+k(1+u)=h+k+\frac{k^2}{4h}.
\end{equation}

We join the pieces below by identifying one vertex labelled $A$
in each of them. All other vertices are distinct between pieces.
Each listed weight applies to \emph{every} cycle of the piece.
We omit pieces of weight zero. For integral $T,\nu$ a piece of
integral weight $j$ can be replaced by $j$ unit copies.
Single cycles are labelled as in the definition of compatibility.
Their unit profiles are $(n,0,0)$ for even $n$ and $(n-2,1,1)$ for
odd $n$.
\subsection{Even cycles}
Use two common endpoints $a,b$ and four internally disjoint paths
between them of lengths $1,n-1,2,n-2$. Pair the first two paths and
the last two to make two $n$-cycles. The union contains a triangle.
Label the endpoints $A,B$ respectively. Alternate on the odd paths.
On each even path place $S$ next to $a$ and alternate from $b$ on
the rest. This pair has unit profile $(2n-4,2,2)$.
A pair of weight $\nu$ and a single cycle of weight $T-2\nu$
therefore give
\[
 (h,k,k)=(nT-4\nu,2\nu,2\nu).
\]

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 site/.style={circle,minimum size=6.4mm,inner sep=0pt,font=\small,
              draw=navy,fill=white,line width=.9pt},
 cut/.style={draw=navy,line width=1.1pt},
 extra/.style={draw=teal,line width=1.1pt,dashed},
 apex/.style={site,draw=teal,fill=teal!7},
 lab/.style={font=\small,fill=white,inner sep=1pt}]
\path (0,0) node[site] (u) {$A$}
      (4,0) node[site] (v) {$B$}
      (0,1.35) node[site] (x) {$B$}
      (4,1.35) node[site] (y) {$A$}
      (2,-.92) node[apex] (s) {$S$}
      (2,-2.16) node[apex] (t) {$S$};
\draw[cut] (u)--(x)--(y)--(v)--(u);
\draw[extra] (u)--(s)--(v)--(t)--(u);
\node[left=2pt] at (u.west) {$u$};
\node[right=2pt] at (v.east) {$v$};
\draw[->,navy!60,line width=.85pt] (5.15,-.38)--(6.45,-.38);
\path (7.5,.65) node[site] (A) {$A$}
      (11.7,.65) node[site] (B) {$B$}
      (9.6,-1.2) node[apex] (S) {$S$};
\draw[cut] (A)--node[lab,above=2pt] {$4\times 15/16$} (B);
\draw[extra] (A)--node[lab,below left=1pt] {$2\times 5/8$} (S)
                   --node[lab,below right=1pt] {$2\times 5/8$} (B);
\end{tikzpicture}
\caption{Two squares with common vertices $u,v$ and the three sites
of an optimal pseudometric. The labels on the right give edge counts
times lengths. The sum is $25/4$.}
\label{two-squares}
\end{figure}

\subsection{Odd lengths at least seven}
Take two cycles that meet only at four vertices $a,b,c,d$
in this cyclic order. Give the consecutive paths the lengths
\[
\begin{array}{c|cccc}
 & ab & bc & cd & da\\ \hline
 C_1&2&n-6&2&2\\
 C_2&1&n-4&1&2
\end{array}
\]
All path interiors are disjoint. The parities disagree on $ab$
and $cd$. A shared $S$ would miss at least one of these two paths,
leaving contradictory conditions on its endpoints. A private $S$
reverses the required parity on the path containing it, as its
complementary arc has the opposite parity. To remove both
discrepancies with private labels would require an interior point
on $ab$ or $cd$ in $C_2$. Both are edges. Hence the pair is
incompatible.

Put $S$ in the interior of $ab$ in $C_1$ and alternate along the
rest of that cycle. In $C_2$ one can then alternate everywhere
except on $cd$. This gives the pair profile $(2n-3,1,1)$.
A pair of weight $\nu$ and a single cycle of weight $T-2\nu$ give
\[
 (h,k,k)=((n-2)T+\nu,T-\nu,T-\nu).
\]

\subsection{Pentagons}
Use the following two pieces. A word lists the labels in order of
local vertex number starting at zero. The last column gives the unit
profile.
\[
\begin{array}{cclc}
 \mathcal B_2 &(01234),\ (13025)&\mathrm{ABBABA}&(8,0,0)\\
 \mathcal B_3 &(01234),\ (03516),\ (14637)&\mathrm{ABABAASA}&(10,2,2)
\end{array}
\]
The vertices $0,1,2,3$ in the first piece and $0,1,4,6$ in the
second form cliques of order four. A compatible labelling would be
a proper three-colouring, so both pieces are incompatible.

For $T\ge3\nu$ use $\mathcal B_3$ of weight $\nu$ and a single
cycle of weight $T-3\nu$. The profile is $(3T+\nu,T-\nu,T-\nu)$.
For $2\nu\le T\le3\nu$ use $\mathcal B_2$ of weight $p=3\nu-T$
and $\mathcal B_3$ of weight $r=T-2\nu$. Then $2p+3r=T$,
$p+r=\nu$ and the profile is
\[
 (8p+10r,2r,2r)=(2T+4\nu,2(T-2\nu),2(T-2\nu)).
\]

\subsection{Finishing the proof of Theorem~\ref{main}}
The pairs and triples indicated in these constructions give weight
$\nu$ in~\eqref{capacity}. In every case~\eqref{value} equals the
corresponding line of~\eqref{formula}. For fixed $T$, each expression
decreases strictly with $\nu$ on its interval. In the even case
the derivative is $-2+2v+4v^2<0$ with $v=\nu/(nT-4\nu)\le1/4$.
For the odd cases the numerator of the correction decreases and
the denominator increases. The two branches agree at the transition.
A heavier packing would therefore contradict the upper bound.
This proves attainment and the assertion about the packing weight.
\hfill$\square$

\section{Equality, scope and open questions}
We record the equality statements needed to distinguish the two
odd branches from the even one.
\paragraph{Even cycles.}
For $\nu>0$ equality holds precisely when there is a labelling with
profile $(nT-4\nu,2\nu,2\nu)$. Every maximiser then has the three
sites in~\eqref{metric}. Indeed, the odd-cycle packing used in
Section~\ref{upper} has $b=2\nu$ and $W\ge4b>3b$, so the equality
criterion of~\cite[Thm.~1]{odd} applies. For an edge-disjoint
decomposition with unit weights, equality forces $\nu$ to be an
integer. The maximum cut has size $nT-2\nu$ by the same criterion,
and every cut has even size because every degree is even.
If $\nu=0$, equality holds precisely for bipartite support.

\paragraph{Pentagons.}
For $2\nu<T<3\nu$ equality is equivalent to the existence of the
profile $(2T+4\nu,2r,2r)$, where $r=T-2\nu$. All maximisers use
exactly three sites as in~\eqref{metric}. Every packing of weight
$\nu$ uses the full capacities and consists of pairs of total weight
$3\nu-T$ and triples of total weight $r$. At $T=2\nu$ equality is
equivalent to a cut of weight $4T$. All maximisers then use two sites
at distance one. These assertions are proved in~\cite[§5]{pairs}.
\paragraph{Question 1. Rigidity for odd cycles.}
For odd $n\ge7$ and $0<2\nu\le T$, must every maximising
pseudometric in the equality case of~\eqref{formula} have just
three sites with profile $((n-2)T+\nu,T-\nu,T-\nu)$?
The construction proves sufficiency. Necessity would in particular
force integral $\nu$ for equality on unit-weight decompositions.
One can ask the same question for $n=5$ and $T\ge3\nu>0$.

\paragraph{Question 2. Mixing different odd lengths.}
Let the cycle lengths $n_C\ge5$ be odd and possibly different.
Keep the same compatibility and packing rules, let
$T=\sum_C c_C$ and $W=\sum_C n_C c_C$, and let $\nu$ be a
packing weight in~\eqref{capacity}. Does every such network satisfy
\begin{equation*}
 \kP(G,w)\ \le\ W-T+\frac{(T-\nu)^2}{4(W-2T+\nu)}\ \text{?}
\end{equation*}
The weight $b$ in~\eqref{edge} counts individual odd cycles subject
to edge capacities. In this question $\nu$ counts incompatible
subfamilies subject to cycle capacities. Taking $b=T$ in~\eqref{edge}
only gives the proposed bound at $\nu=0$. We leave both questions
open.
\paragraph{Scope.}
All the extrema in Theorem~\ref{main} concern $\kP$. The geometric
relaxation is motivated by graph tensors and the asymptotic spectrum
of tensors~\cite{openai,wang,tomar}. A bound for the asymptotic
rank exponent requires a separate transfer argument. The hypotheses
used for this step are discussed in~\cite[§7]{decomp}. We make no
claim here about exact tensor rank at a fixed number of copies.

\paragraph{Proof material.}
The supplementary proofs are part of the argument. For a first
reading of the even case see~\cite{even}. For odd cycles start
with~\cite{packing} and use~\cite{pairs} for the exceptional
interval. The estimates on individual obstructions are in
\cite{decomp,long,pentagons}. The two-row inequality used in the
mixed test is proved in~\cite{polygons}.

From the repository root, run \texttt{python -B paper/v4.0/check.py}
with Python 3.10 or later. This checks the finite certificates and
examples. Run the same command with \texttt{--independent} for the
second implementations. Five Lean files check selected steps.
The geometric reductions and assembly require the written proofs.
The author checked the statements of the main theorems.
OpenAI models developed the proofs, code and drafts.
The proofs and certificates still require independent review.
\begingroup\small\raggedright

\endgroup
\end{document}